\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A Pair Criterion and Prescribed Failure Graphs for Higher-Dimensional Mixed Littlewood Approximation},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\al}{\boldsymbol\alpha}
\newcommand{\ttt}{\boldsymbol\theta}

\newcommand{\rd}[2]{\operatorname{dist}(#1,#2\Z)}
\newcommand{\Fa}{\mathcal F}
\newcommand{\Aq}{\mathbf a}
\newcommand{\Bq}{\mathbf b}

\title[A Pair Criterion for Mixed Multiplicative Approximation]{A Pair Criterion and Prescribed Failure Graphs for Higher-Dimensional Mixed Littlewood Approximation}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
For every prime $p$ and every real dimension $d\ge2$, we construct explicit families of badly approximable real slopes $\al=(\alpha_1,\dots,\alpha_d)$ and shifts $\ttt=(0,\theta_2,\dots,\theta_d)$ (with first real shift zero) in which positivity of the full mixed multiplicative infimum $\inf_{q\in\Z\setminus\{0\}} |q|\,|q-y|_p\prod_{a=1}^d \|q\alpha_a-\theta_a\|>0$ is equivalent to positivity of the positive-denominator liminf on every pair of coordinates, and equivalent to an explicit $p$-adic digit criterion. The resulting set of exceptional $p$-adic shifts $y\in\Zp$ is absolute winning, has Hausdorff dimension one in every nonempty ball, has Haar measure zero, and contains no rational number; countable intersections across systems at a fixed prime remain absolute winning, and the real parameters may be chosen algebraically independent. Furthermore, for any prime $p$ and any $d\ge2$ with the real slopes and shifts fixed once, every prescribed graph on $\{1,\dots,d\}$ occurs as the exact set of failing pairs---while all singleton mixed products stay positive---on a set of $p$-adic shifts of Hausdorff dimension one in every ball. The proof combines primitive integer basis exchanges with explicit lifts of short residue classes and a repeated-column full-rank construction.
\end{abstract}

\maketitle

\section{Setup}
Write $\|x\|=\operatorname{dist}(x,\Z)$, $|p|_p=p^{-1}$.
Fix a prime $p$, integers $d\ge2$ and $m\ge1$ with $A=p^m\ge8$. Put
\[
 C=A^{d+1},\quad Q_j=C^{2^j-1}=p^{n_j},
 \quad c_1=0,\quad c_i=A^{1-i}\quad(2\le i\le d).
\]
Thus $Q_0=1$, $Q_{j+1}=C Q_j^2$. Choose signs $s_j\in\{\pm1\}^d$
with at most one sign change along the coordinates of each column.
Let $e_j=(0,\pm c_2,\ldots,\pm c_d)$ with arbitrary signs. Set
\[
 \al=\sum_{j\ge1}s_j/Q_j,\qquad
 \ttt=c+\sum_{j\ge1}e_j/Q_j .
\]
Require that for every pair of coordinates, their signs agree
infinitely often and disagree infinitely often. For $y\in\Zp$ and a
nonempty set of indices $I$, put
\[
 M_I(q,y)=|q|\,|q-y|_p\prod_{a\in I}\|q\alpha_a-\theta_a\|,
 \qquad M=M_{\{1,\ldots,d\}} .
\]

\section{The equivalence}
Write $\al_{(j)},\ttt_{(j)}$ for truncations including constants and
$\Aq_j=Q_j\al_{(j)}$, $\Bq_j=Q_j\ttt_{(j)}$. The former is integral.
The list of forms up to sign is
\[
 \Fa=\{X_a\}\ \cup\ \{X_a+X_b,X_a-X_b:a<b\}.
\]
For $k\ge1$ let $i$ satisfy $n_{i-1}<k\le n_i$, and let $r$ be any
integer representative of $y\bmod p^k$. Our tests are
\begin{align}
 U_{b,k}&=p^{-k}\rd{br}{p^k},\qquad b=1,2,\label{e:u}\\
 V_{F,k}&=p^{-k}\rd{F(\Aq_i)r-F(\Bq_i)}{L},\label{e:v}\\
 L&=\gcd(p^k F(\Aq_i),Q_i),\qquad F\in\Fa,\quad F(s_i)\ne0.\notag
\end{align}
Here $\rd{x}{L}$ means distance to $L\Z$ even for nonintegral $x$.
In~\eqref{e:v}, $L=p^{\min(n_i,k+v_p(F(s_i)))}$ since
$F(\Aq_i)\equiv F(s_i)\bmod C Q_{i-1}$. These tests are well defined.

\begin{theorem}\label{main}
For every $y\in\Zp$ the following are equivalent.
\begin{enumerate}
\item $\inf_{q\in\Z\setminus\{0\}}M(q,y)>0$.
\item For every pair $I$, $\liminf_{q\to+\infty}M_I(q,y)>0$.
\item All tests~\eqref{e:u}--\eqref{e:v} are bounded below by one
positive constant for all sufficiently large $k$.
\end{enumerate}
The common set of $y$ is absolute winning in $\Zp$, is Haar null and
contains no rational. Countable intersections for a fixed prime are
still absolute winning and have dimension one in every ball.
\end{theorem}

The first assertion implies the second since the omitted distances
are at most one. For example, take $p=2$, $A=8$, $d=3$, and cycle
through the three positive-prefix columns. The conclusion compares
three pairs with the product of all three real factors. Sections 3--5
prove sufficiency of the tests. Section 6 proves necessity by using
at most two real coordinates per test.

\section{Integer bases}
Use bases $B$ built from coordinate columns and allowed sign columns.
With $h$ sign columns set $r_B=1$ for $h\le1$, $r_B=2$ otherwise.
Put $w_B=r_B^{-2}$ and $F_i^B=\lambda_i(B^{-1})_{i,\bullet}$,
where $\lambda_i=r_B$ on sign columns and $1$ otherwise.
We suppress $B$ when the basis is fixed.

\begin{lemma}
Each $F_i$ belongs to $\Fa$ up to sign. If $s$ is a new sign column
and $a=B^{-1}s$, call $i$ active if $a_i\ne0$. At an active $i$,
$b=|F_i(s)|$ is $1$ or $2$ and $r_B\mid b$. Replace column $i$ by $s$,
marking the new data with a tilde. Then
\begin{align*}
 \tilde r&=b,\qquad \tilde F_i=\pm F_i,\qquad
 \tilde F_t=P_t F_t-B_t F_i\quad(t\ne i),\\
 P_t&=\tilde\lambda_t/\lambda_t\in\{1,2\},\qquad
 B_t=\tilde\lambda_t a_t/(\lambda_i a_i)\in\Z,\quad |B_t|\le2,\\
 \tilde w\,(b/r_B)\prod_{t\ne i}P_t&=w_B .
\end{align*}
Moreover $\tilde F_t(s)=0$ for $t\ne i$.
\end{lemma}
\begin{proof}
Delete the rows occupied by coordinate columns. On the remaining
$h>0$ rows the sign columns, up to orientation, are all $h$ nonempty
prefixes of plus signs followed by minuses, by independence. For
$h\ge2$ the inverse uses half the consecutive differences and half
the sum of the endpoints. For $h=1$ it uses one coordinate. The
original sign submatrix has at most $h$ row patterns up to sign.
Indeed, orient each column to start positive. At most $h$ changes occur,
and if $h$ occur the final pattern is the negative of the first.
The $h$ independent rows thus represent every type. A deleted row
gives its own coordinate minus a signed surviving coordinate.

For $h>0$, projection of $s$ selects just one sign column with
coefficient $\pm1$, and the coordinate coefficients are $0,\pm2$.
For $h=0$ all coefficients are $\pm1$. Inverting the column exchange
gives the formulas. For $b=2$ the numerator of $B_t$ is even.
Only the move from one to two sign columns changes the weight.
There $b/r_B=2$ and one other factor $P_t$ is 2.
\end{proof}

\section{Uniform propagation}
Fix $q\ne0$. Write $X_j=q\al_{(j)}-\ttt_{(j)}$,
$R_b(j)=\rd{bq}{Q_j}$ for $b=1,2$, and put
\[
 \nu=1/3,\quad\lambda=c_d/4,\quad
 \ell_j=\min_{F\in\Fa}\|F(X_j)\|,\quad
 H_j=\min_B (R_{r_B}(j)-\nu)w_B\prod_i\|F_i^B(X_j)\|.
\]
For $Q_j\nmid 2q$ we have $Q_j\ell_j\ge\lambda$. For the first
coordinate form this uses that $(\Aq_j)_1$ is a unit modulo $Q_j$.
For every other form $F$, $Q_j F(X_j)$ equals $-F(e_j)$ modulo
one and $\lambda\le|F(e_j)|\le\nu$, by the distinct magnitudes of
the shift digits. These estimates apply at all later levels too.

\begin{lemma}\label{prop}
There is a constant $c_0>0$ depending only on the parameters such
that for any $j_*$ with $Q_{j_*}\nmid2q$,
\[
              |q|\prod_a\|q\alpha_a-\theta_a\|\ge c_0 H_{j_*}.
\]
\end{lemma}
\begin{proof}
Use primes for level $j+1$, suppress $j\ge j_*$ and put $Q=Q_j$,
$Q'=CQ^2$, $s=s_{j+1}$, $e=e_{j+1}$. Then
\[
 X'=X+(qs-e)/Q',\qquad Q'X\in Q\Z^d .
\]
For an arbitrary new basis $B$, write
$v=(R_{r_B}'-\nu)/Q'$, $x_i'=\|F_i(X')\|$. Thus
\[
 Q'v\ge R_{r_B}-\nu,\qquad
 Q'x_i'\ge R_{|F_i(s)|}-\nu\quad(i\text{ active}).
\]
Choose $w$ least among $v$ and the active $x_i'$. If $w=v$ use
$B_*=B$ and $L_t=x_t'$. Otherwise $w=x_i'$ for some active $i$.
Use $B_*=\tilde B$ from the preceding lemma, with
$L_i=(b/r_B)v$, $L_t=P_t x_t'$ for $t\ne i$. Then
\begin{equation}\label{swap}
 Q'v w_B\prod x_t'=Q'w w_{B_*}\prod L_t,\qquad Q'w\ge R_{r_{B_*}}-\nu .
\end{equation}

For $u_t=\|F_t^{B_*}(X)\|$, the key bounds are
\begin{equation}\label{surv}
                u_t\le L_t+4w,\qquad u_t\le5 L_t.
\end{equation}
Indeed $Q'w\ge2/3$. Without a swap the change modulo one is at
most $2(v+\nu/Q')+\nu/Q'\le4w$. In a swap the replaced index
has $u_i\le w+(b/r_B)(v+\nu/Q')+\nu/Q'\le L_i+4w$.
For all other indices the swapped form kills $s$, giving
$u_t\le P_t x_t'+|B_t|w+\nu/Q'$. For active survivors $L_t\ge w$.
For inactive ones the only error is at most
$P_t |F_t(e)|/Q'\le P_t x_t'$ by the fractional part of $Q'F_t(X')$,
with $P_t=1$ if there was no swap. This proves~\eqref{surv}.

Put $K=2\cdot5^d$, $\eta_j=R_1/(Q'\ell_j)$. If $Q'w\ge K R_1$
then $Q'w\ge5^d R_{r_{B_*}}$ and the new term is at least $H_j$.
Otherwise $L_t\ge (1-4K\eta_j)u_t$. For $8K\eta_j\le1$ this gives
$L_t\ge e^{-8K\eta_j}u_t$, and for $8K\eta_j>1$ use $L_t\ge u_t/5$.
Thus $H_{j+1}\ge H_j\exp(-16dK\eta_j)$.

Fix $F\in\Fa$. Write $Z=Q\|F(X)\|\ge\lambda$ and $T=CQ$.
For $b=|F(s)|>0$, reduction and the triangle inequality give
\[
 Z'\ge R_b-\nu,\qquad Z'+R_b'+\nu\ge TZ .
\]
Consequently $\max(Z',R_b'-\nu)\ge T\lambda/4$ since $C\lambda\ge16$.
According as the first or the second term is larger, use the last
summand below alone, or use $Z'\ge R_b-\nu$, to obtain
\[
 \frac1{Z'}\le\frac1{R_b-\nu}-\frac1{R_b'-\nu}+\frac4{T\lambda}.
\]
If $b=0$, $Z'\ge TZ-\nu$ and the last summand suffices.
Both reciprocal differences telescope on their selected steps since
the omitted differences are nonnegative. As $\sum 1/Q_j\le1/(C-1)$
for $j\ge1$, the sum of $1/Z$ is uniformly bounded. Now
$\eta_j\le(2C)^{-1}\sum_{F\in\Fa}1/(Q_j\|F(X_j)\|)$.
Iterate and take the coordinate basis at infinity.
\end{proof}

\section{Starting the estimate}
\paragraph{The real product.}
First ignore the $p$-adic factor. Let $i$ be the first index with
$Q_i\nmid2q$ and put $P=Q_{i-1}$, $Q=Q_i$, $t=q/Q$. Then
\[
 X_i=W+t s_i,\qquad W=q\al_{(i-1)}-\ttt_{(i)} .
\]
The first term in $W$ is half-integral. Every form except the first
coordinate has distance at least $\lambda$ at $W$, since the nonzero
shifts are within relative error $2/C$ of distinct geometric scales
with ratio $1/A\le1/8$, and their two largest magnitudes sum to
less than $1/4$. Fix a basis. Write $u=\|r_B t\|$ and $b_0=\lambda/8$.
Inactive forms are pair forms and retain their separation. Two active
distances below $b_0$ are impossible. Exchanging one column as in
Section 3 gives an inactive form of distance at most $4b_0$.

If $u\ge b_0$, the multiplier $R_{r_B}(i)-\nu$ is at least
$2Q b_0/3$ and even the smallest distance is at least $\lambda/Q$.
If $u<b_0$, all forms except possibly the first coordinate have
distance at least $\lambda-2u$. The multiplier is at least $2/3$.
If the first coordinate occurs as a basis form then $r_B=1$ by
Section 3 and its distance is at least $u$ by half-integrality.
Moreover $Qu^2\ge P^2/(4Q)=1/(4C)$ since $P\mid2q$. These cases
bound $H_i$ away from zero uniformly. Lemma~\ref{prop} proves
the real product bound.

\paragraph{Large valuations.}
Assume the tests eventually exceed $\rho>0$. Then $y\notin\Z$
by $U_{1,k}$. Let $k=v_p(q-y)$ and take $i$ as in Section 2.
Choose fixed $J$ with $n_J$ in the tested range and take $i>J$.
The test $U_{2,n_J}$ gives $Q_J\nmid2q$. At each $J\le j<i$
an active $F$ at level $j$ has distance at least $\rho$ by
$V_{F,n_j}$. Use its last activation there, or level $J$ if none.
The inactive changes after that level $j$ total at most
$2\nu/Q_{j+1}\le\lambda/(2Q_j)$. Hence
$\ell_{i-1}\ge\min(\rho,\lambda/Q_J)/2$.

In the step into $i$, the tests at $k$ give $Q_iw\ge\rho p^k-\nu$
since $L\mid Q_i$. By~\eqref{surv} all survivors are at least
$\ell_{i-1}/5$. Thus~\eqref{swap} gives $H_i\gg p^k$ for large $k$.
Lemma~\ref{prop} proves (1) of Theorem~\ref{main}. Bounded $k$
are covered by the real product bound.

\section{Necessity via lifts}
For clarity write $X_j(q)$ for the truncated vector and $X(q)$ for
the limit. Each coordinate and pair form changes after level $j$ by
at most $4(|q|+1)/Q_{j+1}$. To contradict (2), we need positive
denominators tending to infinity. All congruences below keep the
first $k$ digits of $y$ fixed, so the $p$-adic factor is at most $p^{-k}$.

\begin{lemma}\label{align}
Let $F$ be a pair form on $a,b$ and let $q$ be any integer. There
exist arbitrarily large positive $q'\equiv q\bmod p^k$ for which
\[
 q'\|X(q')_a\|\ll |q|+1,\qquad
 \|X(q')_b\|\le\|F(X(q))\|+O((|q|+1)/Q_h),
\]
where $h$ can be taken arbitrarily large.
\end{lemma}
\begin{proof}
Choose arbitrarily late $h$ with $F(s_h)=0$. Write $\rho=(s_h)_a$.
Take $t\in[1,2)$ congruent to $-\rho X_{h-1}(q)_a$ modulo one
and $q'=q+Q_h t$. The increment is an integer multiple of $Q_{h-1}$
since $C$ clears the shift denominators. In particular it preserves
the residue for large $h$. Then $q'\asymp Q_h$ and modulo one
\[
 X_h(q')_a\equiv(\rho q-(e_h)_a)/Q_h,\qquad
 F(X_h(q'))\equiv F(X_h(q)).
\]
The two tail estimates and the triangle inequality give the result.
\end{proof}

\paragraph{Failure of a form test.}
Take a subsequence $k\to\infty$ with $V_{F,k}\to0$ for one fixed $F$.
Over integers $q\equiv y\bmod p^k$, $F(\Aq_i)q$ fills a coset of
$L\Z$ modulo $Q_i$ by the gcd formula. Choose $1\le q\le Q_i$
minimizing $\|F(X_i(q))\|$. Thus
\[
 \|F(X(q))\|\le p^k V_{F,k}/Q_i + 4(q+1)/Q_{i+1}.
\]
For a coordinate form this gives $q p^{-k}\|F(X(q))\|\to0$ directly.
The $q$ tend to infinity since a bounded subsequence would force an
exact zero, excluded by Section 5. For a pair form apply
Lemma~\ref{align} and take $h$ so large that $(q+1)^2/Q_h\le1$.
Either way some pair violates (2).

\paragraph{Failure of a denominator test.}
If $U_{1,k}\to0$ on a subsequence, take a signed representative
$q\equiv y$ of size $o(p^k)$, possibly zero. Lemma~\ref{align}
on any pair now suffices. For $p=2$, $U_{2,k}=U_{1,k-1}$ for
$k\ge2$.

Let $p$ be odd. Suppose $U_{2,k}\to0$ and choose $z\in\Z$
with $z\equiv2y\bmod p^k$, $|z|=o(p^k)$. Even $z$ reduce to
the preceding case. For odd $z$, fix a pair $a,b$ and a late level
$l$ with $P=Q_{l-1}\ge p^k$ and $Q_l>4(|z|+1)$. Write
\[
 F(X)=(s_l)_a X_a+(s_l)_b X_b,\qquad
 w=-F(X_{l-1}(z/2))+u,\qquad u\in\Z .
\]
Then $CPw$ is integral. Indeed the two slope numerators at level
$l-1$ have the same parity since $C$ is odd, and $C$ clears the shift
denominators. Since $CP$ is odd, choose $u$ so that $CPw$ is odd
and $|w|\le1$. Hence
\[
 q=z/2+Q_l w/2\in\Z,\qquad q\equiv y\bmod p^k,\qquad |q|\le Q_l .
\]
The change from $z/2$ to $q$ contributes an integer to the old
pair form by the same parity observation. Since $F(s_l)=2$,
\[
 F(X_l(q))\equiv F(X_{l-1}(z/2))+w+
                    \frac{z-F(e_l)}{Q_l}\pmod1 .
\]
It follows that $\|F(X(q))\|\ll(|z|+1)/Q_l$. This includes the
entire tail from level $l+1$, even if the next usable sign change is
far away. Apply Lemma~\ref{align} with $(|q|+1)^2/Q_h\le1$. The
resulting positive denominators have
\[
 M_{\{a,b\}}(q',y)\ll (|z|+1)p^{-k}\to0 .
\]
A subsequence fixes the choice of pair form if necessary. Thus every
failure of (3) contradicts (2), proving the equivalence.

\section{Size of the exceptional set}
We detail the absolute game on $\Zp$ with initial radius at most one,
using the convention of~\cite{FLS}. Fix $0<\beta<1/(5p)$. Given
Bob's closed ball of radius $R$, Alice deletes a closed ball of radius
at most $\beta R$. Bob must play a disjoint subball of radius at least
$\beta R$, with new radius plus distance moved at most $R$.
Alice seeks to force the limiting point into the exceptional set.

Write $D=\lceil-\log_p R\rceil$, $g=\lceil-\log_p\beta\rceil$.
The ball fixes $D$ digits. Alice can remove any one descendant at
depth $L_0=D+g$ since $p^{-L_0}\le\beta R$. Bob always has a reply.
Take the old centre and another point at distance the largest power
of $p$ at most $(1-\beta)R$. This distance exceeds $\beta R$, so
one radius-$\beta R$ ball at those centres works. A legal reply to
such a deletion advances depth by at least one and at most $g$.

Schedule the two denominator tests and the form tests, one per turn,
with bounded gaps for each. Countably many systems at a fixed
prime can be included by numbering all tests starting at 1 and using
test $1+v_2(t)$ on turn $t\ge1$ (or cycling for a finite list).

On its turn a denominator test uses $k=L_0+v_p(b)$. In a form
turn take $i$ with $n_{i-1}<L_0\le n_i$. If active set
$k=L_0+v_p(F(s_i))$. Skip this test if inactive or $k>n_i$.
Use in both cases the smaller modulus $p^k$ and normalize by $p^k$.
After dividing numerator and modulus by the coefficient's $p$-part
the coefficient is a unit. Thus these tests depend only on $L_0$
digits. As the next $g$ digits vary, the arguments modulo one form
a translated grid of $p^g$ equally spaced points. Delete the unique
descendant, if any, at distance strictly below $1/(2p^g)$ from zero.
If none, or if skipping, delete any one descendant.

These scheduled lower bounds propagate to all later denominator
tests at bounded cost, since reduction to an earlier depth only
decreases the unnormalized distance and the gaps are bounded.
For a form at depth $k$ use its last scheduled $L_0\le k-1$.

If $L_0$ belongs to the same block, this turn was active and
$L_0+v_p(F(s_i))\le k$. The same propagation applies because
the affine coefficients are unchanged and $p^k\mid L$ in~\eqref{e:v}.
Otherwise $k-n_{i-1}$ is bounded. Reducing the numerator modulo
$Q_{i-1}$ leaves $F(s_i)r-F(e_i)$, so
\[
 V_{F,k}\ge p^{n_{i-1}-k}
 \big(U_{|F(s_i)|,n_{i-1}}-\nu/Q_{i-1}\big).
\]
The right side is eventually bounded away from zero. This proves
absolute winning, including for countable intersections.

For completeness, fix a starting ball of radius $p^{-a}$. Take
$\beta=p^{-g}$ with arbitrarily large integral $g$. At each move
retain all legal child balls of radius $\beta R$ whose centres lie in
the concentric radius-$R/p$ ball, with $R$ a power of $p$. At least
$p^{g-1}-1$ such children survive. Every infinite path yields a
winning point. Keeping exactly this many and splitting mass equally,
each ball at depth $a+ng$ has mass at most $(p^{g-1}-1)^{-n}$.
Rounding arbitrary depths down to these depths bounds ball mass by
a constant times radius to exponent $\log_p(p^{g-1}-1)/g$. Summing
over covers gives this dimension lower bound. Let $g\to\infty$.
The $p^j$ balls at depth $j$ give the opposite bound one.

Independent Haar digits contain runs of zeroes of every finite length
almost surely, by testing disjoint blocks. Thus $\liminf U_{1,k}=0$
almost surely. Finally suppose $y=a/b$ with $p\nmid b$. Write
$\sigma_h=(s_h)_1$. The partial sums of $\sum_h\sigma_h/Q_h$
modulo $b$ repeat a value infinitely often. For arbitrarily late
$j<i$ with equal sums take $k=n_i-n_j>n_{i-1}$ and
$B=\sum_{h=j+1}^{i}\sigma_h Q_i/Q_h$. Then $b\mid B$ and
$(\Aq_i)_1\equiv B\bmod p^k$. For the first coordinate $L=p^k$,
so the test is at most
\[
             |a/b|\cdot |B|/p^k\le 2 |a/b| Q_j/Q_{j+1}\to0 .
\]
This completes the proof of Theorem~\ref{main}.

\section{Examples and scope}
\begin{corollary}
At a fixed prime one may choose one real system for each $d\ge2$,
with all slopes and all nonzero real shifts across the entire list
algebraically independent and individually badly approximable.
A common $y$ satisfying (1) exists in every $p$-adic ball.
\end{corollary}
\begin{proof}
The unshifted first coordinate is badly approximable by the real
product bound of Section 5. Its sign sequence was arbitrary, since
that proof did not require recurrence. This covers all slope series.
For $\xi=\sum\epsilon_j/Q_j$ and $c^{-1}\in\Z_{>0}$ one has
$\|q c(1+\xi)\|\ge c\|q\xi\|$, giving the shift assertion.

Initially allow all digit sequences without imposing recurrence.
For any finite list of systems after any finite digit prefixes the
possible sums satisfy no nonzero polynomial identity. Indeed fix a
point, and within one system choose a joint digit occurring infinitely
often. Replace it at arbitrarily late positions by each allowed digit.
The difference quotients force all corresponding directional derivatives
of any polynomial identity to vanish at the point. The joint digit
set affinely spans the whole coordinate space with the zero shift
omitted, by the prefix patterns, their negatives and the free shift
signs. Repeat in every system and iterate on derivatives. A nonzero
polynomial would give a nonzero constant identity, impossible.

Enumerate nonzero integer polynomials in the countable coordinate
list. At each stage extend the relevant prefixes to exclude zero for
the next polynomial on the whole remaining tail box, possible by
continuity and shrinking tails. Extend also the first $j$ systems at
stage $j$ to guarantee infinite sequences. Algebraic independence
forces recurrence, since eventual agreement or disagreement makes a
difference or sum rational. Now apply Section 7.
\end{proof}

The one-real-coordinate mixed question is equation (4) of~\cite{BDM}.
The construction and the game here build on the one-coordinate
argument in~\cite{TP} and the companion real-product preprint~\cite{TF}.
Our proof gives a higher-dimensional criterion within a particular
family. It does not answer homogeneous Littlewood or the mixed
problem with integer $p$-adic target. In fact Section 7 excludes
such a target for this family.

\section{One omitted pair can change the answer}\label{sharp}
\begin{theorem}\label{minimal}
In dimension three, for every prime $p\ge1009$ take $A=p$.
Use in order the repeating columns
\[
 (+,-,-),\qquad (+,+,-),\qquad (+,+,+).
\]
The real shift signs may be arbitrary. There is a set of $y$ of
Hausdorff dimension one in $\Zp$ on which
\[
 \inf_{q\ne0}M_{\{1,3\}}(q,y)>0,\qquad
 \inf_{q\ne0}M_{\{2,3\}}(q,y)>0,\qquad
 \liminf_{q\to+\infty} M_{\{1,2\}}(q,y)=0 .
\]
In particular every individual real factor combined with the
$p$-adic factor passes, while the full product fails.
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{main} applies without changing the scales
to any sublist of two or more coordinates in their inherited order.
Every restricted sign column still has at most one change and the
nonzero shift magnitudes are still separated. At most one coordinate
is unshifted. If none is, the first-coordinate exception in Sections
4 and 5 is unnecessary. The same constants $\lambda,\nu$ work.
The rational exclusion there was for the whole list and is not
needed in this application.

Call the two denominator tests, all three coordinate tests and the
active pair tests on $\{1,3\}$ and $\{2,3\}$ the retained tests. At each
depth there are seven. The modulus is always $p^k$, with a unit
coefficient. We will satisfy all the retained tests eventually while
making the test for $X_1+X_2$ arbitrarily small. Let
$r_k\in[0,p^k)$ represent $y$ and $t_k=r_k/p^k$. For digit $a_k$,
\[
                 t_k=(a_k+t_{k-1})/p,\qquad t_0=0.
\]
At each individual depth, each retained test sees a translated
$p$-point grid as the new digit varies. At threshold
$\delta=1/2000$, at most $7(2\delta p+1)$ digits fail some test.
We can even require $1/9\le a_k/p\le1/7$, since
$2p/63-1>7(2\delta p+1)$ for $p\ge1009$.

For sufficiently large multiples $i$ of three, put
$B_i=n_{i-1}+4$. Use the following two intervals of digit depths
\[
 v=n_{i-2}-i+1,\ldots,n_{i-2},\qquad k=B_i+v.
\]
All these intervals are disjoint, as follows from $n_j=4(2^j-1)$.
On the lower interval impose the restricted digit choice just given.
Thus $1/9\le t_v\le 1/7+1/p$. On the upper interval choose $a_k$
so that
\[
 \|t_k+t_v-1/2\|\le (2p^j)^{-1}
 \quad\text{at the $j$th step of the interval.}
\]
Indeed the error modulo one multiplied by $p$ is the previous
error modulo one, since $p$ is odd. The $p$ lifts can all be realized
by varying $a_k$, so the least absolute error divides by $p$ at each
step.

For these $k$ one has $n_{i-1}<k\le n_i$ and $p^{B_i}=C Q_{i-1}$.
The three normalized coordinate arguments in~\eqref{e:v}, before
taking distance, equal modulo one
\[
             t_k+t_v,\quad t_k+t_v,\quad t_k-t_v
\]
up to individual errors at most $p^{-v}+p^{-k}$. In fact
$\Aq_i=p^{B_i}\Aq_{i-1}+s_i$ and
$\Bq_i=p^{B_i}\Bq_{i-1}+e_i$. Modulo $p^v$, the preceding
numerators reduce to $s_{i-1}$ and $e_{i-1}$ respectively since
$v\le n_{i-2}$ and $C$ clears the shift denominators.

Thus $t_k$ is close modulo one to $1/2-t_v$. The first two coordinates
are close to $1/2$, the third to $1/2-2t_v$ and the two retained active
sums to $1-2t_v$. All seven distances, including those for $t_k$
and $2t_k$, exceed $1/10$ for large $i$. But at the last step
\[
             V_{X_1+X_2,k}\le p^{-i}+2(p^{-v}+p^{-k})\longrightarrow0 .
\]
This construction only specifies a zero-density set of digits.

Fix any positive integer $L$. In each gap between the specified
intervals, group the digits into consecutive blocks of length $L$,
leaving at most $L-1$ digits at the end of the gap. For a full block
retain every choice passing all seven tests at its last depth with
threshold $\delta$. Each test sees a translated grid of $p^L$ points
as its coefficient is a unit. Thus at least $p^L/2$ choices remain.
At leftover positions use the single-digit choice at the start of this proof.

At all sufficiently late depths the retained tests now have a common
positive lower bound depending on $L$. Indeed at the designated
depths, including every depth of the two special intervals and the
ends of full blocks, they exceed or equal $\delta$. Between such
depths a denominator test loses at most a factor $p^L$ by reduction
to the preceding designated depth. A form test within the same
scale interval has the same bound. Across a scale boundary reduce
instead to the preceding designated depth $k_0\le n_{i-1}$. The
numerator modulo $p^{k_0}$ is $F(s_i)r-F(e_i)$, so the distance
after normalization is at least $p^{-L}(\delta-\nu p^{-k_0})$.
This proves the two lower bounds and the failure of the remaining
pair by the necessity argument of Section 6.

Through depth $n$ only $O((\log n)^2)$ digits lie in the special
intervals, and only $O(L\log n)$ are leftovers. Splitting mass
uniformly at each full block and fixing the other admissible digits
as a function of the past gives every depth-$n$ ball mass at most
\[
 (p^L/2)^{-n/L+o(n)} .
\]
Indeed each completed full block along a path contributes a factor
at most $2/p^L$, and at most one block is incomplete. The same
covering argument as in Section 7 gives dimension at least
$1-\log_p(2)/L$. Taking the union over $L$ proves the theorem.
\end{proof}

All three singleton inequalities follow by dropping factors. In
particular, intersecting only the one-real-coordinate conditions
can leave a set of failures of full dimension. This statement concerns
a prescribed family of slopes and the dimension in the shift variable.

\section{Prescribing every pair}\label{graph}
There is a general form of Section 9. It works even at 2 and
permits separate prescriptions for a sum and a difference.

\begin{theorem}\label{patterns}
Fix any prime $p$, dimension $d\ge2$ and scale as in Section 1.
Let the sign sequence contain infinitely many blocks consisting of
two consecutive copies of the cycle of all $d$ nonempty positive-prefix
columns in order. Fix all real digits. For any $\mathcal E\subseteq\Fa$
there is a set of $y$ of Hausdorff dimension one in every ball
of $\Zp$ on which both denominator tests pass and precisely the
form tests in $\mathcal E$ tend to zero along respective active
subsequences. For each nonempty $I\subseteq\{1,\ldots,d\}$,
\begin{align*}
 \inf_{q\ne0} M_I(q,y)>0
       &\quad\text{if $I$ contains no targeted support,}\\
 \liminf_{q\to+\infty}M_I(q,y)=0
       &\quad\text{otherwise.}
\end{align*}
A targeted support is the set of indices used by a form of
$\mathcal E$. In particular, by targeting only sums, any graph of
failing pairs is possible with every singleton passing. The slopes
and nonzero shifts may be algebraically independent, with the
same real data for every prescription.
\end{theorem}

\begin{proof}
The sublist argument also covers singletons. Use just the coordinate
form, $r_B=w_B=1$ and the signs $\pm1$ in Sections 3--5.
For the empty list of targets use Section 7. Otherwise target
the forms in turn, each infinitely often.

For target $F$ choose an end index $i$ in the second cycle with
$F(s_i)\ne0$, possible since a cycle spans. Fix its phase per target,
spacing successive indices at least $d+1$ apart. Put
\[
 S=(s_i,s_{i-1},\ldots,s_{i-d}),\qquad
 h_r=\frac{F(s_{i-r})}{F(s_i)}\quad(0\le r\le d).
\]
Here $S$ has full row rank, $h_r\in\{0,\pm1\}$, and $h_0=h_d=1$.
Repeating a column gives the second unit coefficient even for a
form active just once per cycle.

\paragraph{A single relation.}
On the torus of $d+1$ real variables $T=(T_0,\dots,T_d)$, impose
\[
                   T_0=-\sum_{r>0} h_r T_r\pmod1 .
\]
For any other active form $G$ at $i$, the restriction of $GST$ to
this relation is nonconstant. Otherwise $GS$ is proportional to
$FS$ and hence $G$ to $F$. Both $T_0$ and $2T_0$ are also
nonconstant there. In the $d$ free variables choose a closed
rectangular box in $(0,1)^d$ of positive widths avoiding every
integer level of these finitely many nonconstant forms. Only finitely
many hyperplanes meet the cube. Over all the finitely many target
types take a common minimum width $w>0$ and a common distance
$4\delta>0$ from those integer levels. We may decrease $\delta$.

\paragraph{Depths for the digits.}
Write $b_j=n_j-n_{j-1}=m(d+1)2^{j-1}$. In the stage ending at
index $i$ use $d+1$ intervals, each of length $i$. For $1\le j\le i$
take the following depths, starting from the lowest interval.
\[
 v_d(j)=n_{i-d-1}-i+j,\qquad
 v_r(j)=b_{i-r}+v_{r+1}(j)\quad(r=d-1,\ldots,0).
\]
Start sufficiently late. The intervals are disjoint since all jumps
exceed $i$. The highest ends at $n_i-b_{i-d}$ and starts above
$n_{i-1}$. The next stage starts later even if the next index is $i+d+1$.
All intervening gaps tend to infinity.

For $k=v_0(j)$, abbreviate $v_r=v_r(j)$ and again write
$t_u=r_u/p^u$. The normalized numerator for $G$ in~\eqref{e:v}
is congruent modulo one to
\begin{equation}\label{cascade}
 \sum_{r=0}^d\big(G(s_{i-r})t_{v_r}-G(e_{i-r})p^{-v_r}\big).
\end{equation}
For a pair form and $p=2$ this congruence even holds modulo two.
Indeed the remainder on expanding $d+1$ digits is
\[
 p^{b_{i-d}-v_d}\big(G(\Aq_{i-d-1})r_k-G(\Bq_{i-d-1})\big).
\]
The exponent is at least $m(d+1)$ and the denominator divides
$p^{m(d-1)}$. Also replacing $r_k/p^{v_r}$ by $t_{v_r}$ changes
the sign terms by even integers for pair forms.

\paragraph{Filling the intervals.}
Let $N=2+d+\binom d2$. Take $2N\delta<\min(w,1)/4$ and fix a
sufficiently large integer $L$. In each ordinary gap and each of the
$d$ lower intervals, use full blocks of $L$ digits from the start,
with an arbitrary remainder. At full block endpoints enforce all
$N$ tests with threshold $\delta$, using the smaller modulus $p^k$
at depth $k$. In a lower interval $r$ require in addition that $t_{v_r}$
lies in its prescribed box interval. Each test eliminates at most
$2\delta p^L+2$ choices by the grid argument, since the valuation
of its coefficient is at most one. The interval allows at least
$w p^L-1$ choices before exclusions. Thus the restrictions can be
met, and ordinary blocks have at least $p^L/2$ surviving choices.

In the highest interval choose the new digit successively to give
\[
           \Big\|\sum_{r=0}^d h_r t_{v_r(j)}\Big\|\le1/(2p^j).
\]
Multiplication by $p$ recovers the preceding argument modulo one,
and the new digit supplies every lift since $h_0=1$. At the common
endpoints $j=L,2L,\ldots$ the other variables are in their box.
The deviation from the prescribed relation changes each other test
argument by at most $p^{-L}$ before the vanishing shift errors
in~\eqref{cascade}. All tests except the targeted form therefore
pass there at threshold $\delta$, taking $L$ and the starting index
large enough.

At $j=i$ the true test for $F$ tends to zero since the argument approaches an integer. For pair forms $F(s_i)=\pm2$,
so even at $p=2$ it approaches an even integer. This handles the actual gcd modulus.
The retained tests have checkpoint gaps at most $2L$ eventually,
hence pass uniformly by the reduction argument of Section 9.
The lifting proof then forces failure on each targeted support.
Dropping factors or applying the sublist bound proves the pattern.

Through depth $n$ only $O_d((\log n)^2+L\log n)$ digits are special
or remainders. The mass argument of Section 9 applies after any
finite prefix. Finally prescribe disjoint double cycles with infinitely
many free positions. The difference-quotient proof of Section 8
uses just these free positions, giving algebraic independence.
\end{proof}

\section*{Computational and source notes}
\paragraph{A computable choice for one system.}
For computable signs set $N=d^2+2$, $\omega=1/(8N)$ and take
$B$ minimal with $p^B\ge8N$. At depths $k=B,2B,\ldots$, choose
the least next block of $B$ digits for which all current tests are at
least $\omega$, using modulus $p^k$ even for the form tests.
Each test sees a translated grid of at least $p^B/2$ points with
equal multiplicities, since an active coefficient is a unit
or is twice a unit at 2. At most the fraction $2\omega+2/p^B$
fails per test. Hence at least half the choices survive. Earlier
depths within the same block of indices $(n_{i-1},n_i]$ propagate
forward with loss at most $p^B$ when the coefficients agree.
If the previous multiple $k_0$ of $B$ lies before that block,
reduce modulo $p^{k_0}$ instead. The numerator becomes
$F(s_i)r-F(e_i)$, so the enforced denominator test gives at least
$p^{-B}(\omega-\nu p^{-k_0})$ after normalization. Thus the
constructed $y$ passes all tests eventually.

For example, at $p=2$ an active pair form can have coefficient of
valuation one. Its progression at depth $k<n_i$ then has spacing
$2^{k+1}$ modulo $Q_i$. Using only $2^k$ in the converse would
give a smaller distance which need not be attained. The gcd in
Section 2 specifies the actual spacing. Take $A=8$, $d=2$,
$s_1=(1,-1)$, $e_1=(0,-1/8)$, $k=r=1$ and $F=X_1-X_2$.
The numerator is $527/8$, at distance $15/8$ from $4\Z$ but only
$1/8$ from $2\Z$. At $k=n_i$ it automatically
caps that spacing at $Q_i$.

The accompanying verification archive provides exact finite checks of primitive basis exchanges, first-scale residue progressions, greedy block choices, explicit witness bounds, and full-rank target stages.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}